\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=1.25in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,microtype}
\usepackage[dvipsnames]{xcolor}
\definecolor{darkgoldenrod}{rgb}{0.60,0.43,0.02}
\usepackage[colorlinks=true,linkcolor=darkgoldenrod,citecolor=darkgoldenrod,urlcolor=darkgoldenrod]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{plain}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}

\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Nm}{\operatorname N}

\newcommand{\cP}{\mathscr P}

\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2em}

\newcommand{\GQ}{G_{\Q}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Sur}{\operatorname{Sur}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\disc}{\operatorname{disc}}

\newcommand{\cD}{\mathcal D}

\title[Galois embedding problems and number field counting]{Galois embedding problems and number field counting}
\author[A. Ray]{Anwesh Ray}
\address{Chennai Mathematical Institute, H1, SIPCOT IT Park, Kelambakkam, Siruseri, Tamil Nadu 603103, India}
\email{anwesh@cmi.ac.in}
\date{October 22, 2026}
\begin{document}

\begin{abstract}
Let $p$ be a prime number and
$1\to H\to G\xrightarrow{q}T\to1$ be an exact sequence
of finite groups, where $H$ is a nontrivial $p$-group. Fix a continuous surjection
$\pi:\GQ\twoheadrightarrow T$ and finitely many
$H$-conjugation-invariant local conditions $\cD$.
Let $N_{G,\pi,\cD}(X)$ count the continuous surjections
$\rho:\GQ\twoheadrightarrow G$ satisfying
$q\circ\rho=\pi$ and these local conditions, with
$|\Delta_{F_\rho}|\leq X$, where
$F_\rho=\overline{\Q}^{\ker\rho}$.

If at least one such lift exists, we prove that,
for every $\varepsilon>0$,
\[
 X^{p/(|G|(p-1))}
 \ll_{G,\pi,\cD} N_{G,\pi,\cD}(X)
 \ll_{G,\pi,\cD,\varepsilon}
 X^{p/(|G|(p-1))+\varepsilon}
\]
for all sufficiently large $X$. This establishes the power of $X$ predicted by
Alberts's conjecture for every finite $p$-group
kernel, without any solvability assumption on $T$. If every element of order $p$ in $H$ lies in $Z(H)$,
then every nonempty family satisfies the asymptotic
predicted by Alberts:
\[
 N_{G,\pi,\cD}(X)
 \sim C_{G,\pi,\cD}
 X^{p/(|G|(p-1))}(\log X)^{b_V-1},
\]
with $C_{G,\pi,\cD}>0$. As an application, for odd $p$ and $m\geq2$, we obtain
discriminant asymptotics for surjective lifts of a fixed
residual Galois representation to $\GL_d(\Z/p^m\Z)$,
subject to finitely many local conditions, whenever
such a lift exists.
\end{abstract}
\maketitle
\section{Introduction}

Malle's conjectures concern the number of extensions of a number
field with prescribed Galois group and bounded discriminant
\cite{Malle2002,Malle2004}. Let $k$ be a number field and let $1\neq G\subseteq S_n$ be a
transitive permutation group. Denote by $N_{k,G}(X)$ the number
of $k$-isomorphism classes of degree-$n$ extensions $E/k$ such
that $\Nm_{k/\Q}(\mathfrak d_{E/k})\leq X$ and the Galois group
of the Galois closure of $E/k$, acting on the $k$-embeddings of
$E$, is permutation isomorphic to $G$. Here
$\mathfrak d_{E/k}$ is the relative discriminant ideal. For
$g\in G$, define
$\operatorname{ind}(g)
=n-\#(\{1,\ldots,n\}/\langle g\rangle)$, and put
$a(G)=\min_{1\neq g\in G}\operatorname{ind}(g)$.
Thus $\operatorname{ind}(g)$ is $n$ minus the number of orbits
of $g$.

The weak form of Malle's conjecture \cite{Malle2002} predicts
that, for every $\varepsilon>0$,
\[
 X^{1/a(G)}
 \ll_{k,G}N_{k,G}(X)
 \ll_{k,G,\varepsilon}X^{1/a(G)+\varepsilon}
\]
for all sufficiently large $X$.

The strong form also specifies a logarithmic factor. Let
$\mathcal C_{\min}(G)$ be the set of conjugacy classes of
elements of index $a(G)$. Set $M=|G|$, write
$G_k=\Gal(\overline{k}/k)$, and let $\chi_M:G_k\to(\Z/M\Z)^\times$ be the mod-$M$ cyclotomic
character. The action
$\sigma\cdot[g]=[g^{\chi_M(\sigma)^{-1}}]$ preserves
$\mathcal C_{\min}(G)$. Set
$b(k,G)=\#(G_k\backslash\mathcal C_{\min}(G))$.
The original strong form
\cite[Conjecture~1.1]{Malle2004} predicts a constant
$c_{k,G}>0$ such that
\[
 N_{k,G}(X)
 \sim c_{k,G}X^{1/a(G)}(\log X)^{b(k,G)-1}
\]
as $X\to\infty$. Both invariants depend on the chosen
permutation representation. Kl\"uners \cite{Kluners2005}
showed that the predicted logarithmic exponent is incorrect
in general. His example is compatible with the weak form of the conjecture.

Throughout this paper, all homomorphisms between profinite
groups are continuous, and finite groups have the discrete
topology. We consider finite groups in their regular
permutation representation. A surjection
$\rho:\GQ\twoheadrightarrow G$ cuts out the field
$F_\rho=\overline{\Q}^{\ker\rho}$, which is Galois over $\Q$
with Galois group isomorphic to $G$. Conversely, each
$G$-Galois extension gives $|\Aut(G)|$ such surjections. An element $g\in G$ of order $r$ has $|G|/r$ orbits in the
regular action. Consequently,
$\operatorname{ind}_{\mathrm{reg}}(g)
=|G|(1-\operatorname{ord}(g)^{-1})$ and
$a_{\mathrm{reg}}(G)=|G|(1-\ell_G^{-1})$, where $\ell_G$
is the smallest prime divisor of $|G|$.

Let $p$ be a prime number and fix a surjection
$\bar\rho:\GQ\twoheadrightarrow\GL_d(\F_p)$ and an integer
$m\geq2$. One can ask how many surjective lifts to
$\GL_d(\Z/p^m\Z)$ have splitting field of discriminant at most
$X$. Deformation theory
provides methods for constructing lifts with prescribed
properties. More generally, suppose that
\begin{equation}\label{eq:extension}
 1\longrightarrow H\longrightarrow G\xrightarrow{q}T
 \longrightarrow1
\end{equation}
is an exact sequence of finite groups in which $H$ is a
nontrivial $p$-group. Fix a surjection
$\pi:\GQ\twoheadrightarrow T$, and put
$L=\overline{\Q}^{\ker\pi}$. A surjection
$\rho:\GQ\twoheadrightarrow G$ satisfying
$q\circ\rho=\pi$ is called a proper solution of the embedding
problem determined by \eqref{eq:extension} and $\pi$. For a proper solution $\rho$, the equality
$\ker\pi=\rho^{-1}(H)$ gives
$\ker\rho\subseteq\ker\pi$. Hence $L\subseteq F_\rho$,
$\Gal(F_\rho/\Q)\simeq G$, and $\Gal(F_\rho/L)\simeq H$.
In particular, $[F_\rho:\Q]=|G|$ and $[F_\rho:L]=|H|$. We order proper solutions by the absolute discriminant
$|\Delta_{F_\rho}|$ of the full splitting field. We find that
\[|\Delta_{F_\rho}|=|\Delta_L|^{|H|}
\Nm_{L/\Q}(\mathfrak d_{F_\rho/L}),\] where
$\mathfrak d_{F_\rho/L}$ is the relative discriminant ideal.
Since $L$ and $|H|$ are fixed, this is equivalent (up to a
fixed scaling) to ordering by the norm of the
relative discriminant.

We first recall Alberts's conjecture \cite[Conjecture~3.10]{Alberts2021}. Assume that a
proper solution $\rho_0:\GQ\twoheadrightarrow G$ exists.
Let $N_{G,\pi}(X)$ denote the number of surjections
$\rho:\GQ\twoheadrightarrow G$ satisfying $q\circ\rho=\pi$
and $|\Delta_{F_\rho}|\leq X$. For each nontrivial normal subgroup $N\trianglelefteq G$
contained in $H$, set
\[a(N)=\min_{1\neq n\in N}
\operatorname{ind}_{\mathrm{reg}}(n).\]
All indices here are computed in the regular
permutation representation of $G$.
Let $\mathcal C_{\min}(N)$ be the set of $N$-conjugacy
classes of elements attaining this minimum. A continuous homomorphism
$\varphi:\GQ\to G$ defines an action on
$\mathcal C_{\min}(N)$ by
\[\sigma\star[n]_N=
[\varphi(\sigma)n^{\chi_M(\sigma)^{-1}}
\varphi(\sigma)^{-1}]_N.\]
Denote the number of orbits by $b_\varphi(N)$.

Following \cite[Definition~3.8]{Alberts2021}, define
\[
 \mathcal B_{\rho_0}
 =
 \max_{\substack{
       1\neq N\trianglelefteq G,\ N\subseteq H\\
       a(N)=a(H)}}
 \max_{\substack{
       \varphi:\GQ\to G\\
       \varphi\equiv\rho_0\pmod N}}
 b_\varphi(N).
\]
The homomorphisms in the inner maximum are continuous
and need not be surjective. The congruence means equality
after composition with $G\to G/N$.

Alberts's conjecture predicts a constant $c_{G,\pi}>0$
such that
\begin{equation}\label{eq:alberts-prediction}
 N_{G,\pi}(X)
 \sim c_{G,\pi}X^{1/a(H)}
                 (\log X)^{\mathcal B_{\rho_0}-1}
 \quad\text{as }X\to\infty.
\end{equation}
Thus the predicted power of $X$ is determined by the
minimum index among the nonidentity elements of the
kernel $H$. We now specialize Alberts's predicted exponent to our
$p$-group kernel. In the regular representation,
$\operatorname{ind}_{\mathrm{reg}}(h)
=|G|(1-\operatorname{ord}(h)^{-1})$.
Since every nonidentity element of $H$ has $p$-power
order and $H$ contains an element of order $p$,
the minimum is \[a(H)=|G|(1-p^{-1}).\]
Thus the predicted power is $X^\alpha$, where
\[\alpha=\frac{p}{(|G|(p-1))}.\]

The logarithmic invariant also simplifies in this setting.
Let $\mathcal C_p(H)$ be the set of $H$-conjugacy classes
of elements of order $p$. The fixed quotient $\pi$ defines
an action on this set by
$\sigma\star[h]_H=
[g_\sigma h^{\bar\chi_p(\sigma)^{-1}}g_\sigma^{-1}]_H$,
where $q(g_\sigma)=\pi(\sigma)$ and
$\bar\chi_p:\GQ\to\F_p^\times$ is the mod-$p$ cyclotomic
character. The action is independent of the chosen lift
$g_\sigma$, since conjugation by $H$ acts trivially on
$H$-conjugacy classes. Put
$b_\pi=\#(\GQ\backslash\mathcal C_p(H))$. Then
\[
 \mathcal B_{\rho_0}=b_{\rho_0}(H)=b_\pi.
\]
Alberts's prediction specializes to
\[
 N_{G,\pi}(X)
 \sim c_{G,\pi}
 X^{p/(|G|(p-1))}(\log X)^{b_\pi-1}.
\]
Under the additional hypothesis that every element
of order $p$ in $H$ is central in $H$, the group
$V=\{h\in H:h^p=1\}$ is elementary abelian, and
$\mathcal C_p(H)$ identifies with $V\setminus\{0\}$.
In this case,
$\mathcal B_{\rho_0}=b_\pi=b_V$, where
\[b_V=\#(\GQ\backslash(V(-1)\setminus\{0\}))\]
for the action
$\sigma\star v=\bar\chi_p(\sigma)^{-1}\pi(\sigma)(v)$.

Alberts \cite[Theorem~1.4 and Corollary~1.5]{Alberts2021}
used the Greenberg--Wiles formula to prove the matching
bounds
$N_{G,\pi}(X)\asymp X^\alpha(\log X)^{b_\pi-1}$
for abelian $H$. Alberts and O'Dorney \cite{AO2021,AO2023}
subsequently obtained the full asymptotic. Alberts \cite{Alberts2020} studied upper bounds obtained
by successive abelian extensions. His results give the
weak Malle upper bound for nilpotent groups. Koymans and Pagano \cite{KP2023} prove the strong form
of Malle's conjecture in the regular representation
for nilpotent groups whose elements of order $\ell$
are central, where $\ell$ is the smallest prime divisor
of the group order. Alberts, Lemke Oliver, Wang and Wood \cite{ALOW2025}
give an inductive framework for summing fixed-quotient
counting formulas. Their applications are restricted to abelian
normal subgroups and normal subgroups isomorphic to
products of $S_3$. 
In a related counting problem, lower bounds for
unrestricted $\GL_2(\F_\ell)$-extensions were obtained
from elliptic curves in \cite{RayGL2}.

\subsection{Main results}
Fix a prime $p$ and a finite group $G$ with a nontrivial
normal $p$-subgroup $H$. Put $T=G/H$, and let
$q:G\twoheadrightarrow T$ be the quotient map.
Fix a continuous surjection
$\pi:\GQ\twoheadrightarrow T$, and set
$L=\overline{\Q}^{\ker\pi}$. Fix embeddings of decomposition groups
$G_{\Q_v}\subset\GQ$, and let $S$ be a finite set of
places containing $p$, $\infty$, and every prime
ramified in $L$. For each $v\in S$, choose a subset
$\cD_v$ of the continuous homomorphisms
$\psi:G_{\Q_v}\to G$ satisfying
$q\circ\psi=\pi|_{G_{\Q_v}}$. Assume that $\cD_v$
is stable under conjugation by $H$, and write
$\cD=(\cD_v)_{v\in S}$. There are no local
restrictions outside $S$.

Define
\begin{equation}\label{eq:count}
 N_{G,\pi,\cD}(X)
 =
 \#\left\{\rho\in\Sur(\GQ,G):
 \begin{array}{l}
 q\circ\rho=\pi,\\
 \rho|_{G_{\Q_v}}\in\cD_v
       \text{ for every }v\in S,\\
 |\Delta_{F_\rho}|\leq X
 \end{array}\right\}.
\end{equation}
Here $\Sur$ denotes continuous surjective
homomorphisms. All the data $G$, $H$, $\pi$, $S$,
and $\cD$ remain fixed as $X\to\infty$.
\begin{theorem}\label{thm:weak}
Put $B=|H|^{[L:\Q]}-1$. There is a constant $C>0$
such that
\[N_{G,\pi,\cD}(X)\leq CX^\alpha(\log(X))^B\]
for every $X\geq2$. If a proper solution satisfying
the local conditions exists, then there are a
constant $c>0$ and an integer $b\geq1$ such that
\[N_{G,\pi,\cD}(X)\geq cX^\alpha(\log X)^{b-1}\]
for all sufficiently large $X$. In particular,
every nonempty fiber satisfies
\[\lim_{X\to\infty}
\frac{\log N_{G,\pi,\cD}(X)}{\log X}
=\frac{p}{|G|(p-1)}.\]
\end{theorem}

For the asymptotic, suppose that every element of
order $p$ in $H$ belongs to $Z(H)$. Then
\begin{equation}\label{eq:V}
 V=\{h\in H:h^p=1\}.
\end{equation}
Regard $V$
as an $\F_p$-vector space, and let $V(-1)$
denote the Galois module with action
\begin{equation}\label{eq:twistedaction}
 \sigma\star v
 =\bar\chi_p(\sigma)^{-1}\pi(\sigma)(v).
\end{equation}
Here $\pi(\sigma)(v)$ denotes conjugation by any
lift of $\pi(\sigma)$ to $G$. This is independent
of the lift because $H$ centralizes $V$. Recall that
$b_V=\#(\GQ\backslash(V(-1)\setminus\{0\}))$.

\begin{theorem}\label{thm:strong}
Suppose that every element of order $p$ in $H$
is central in $H$. If the fiber in
\eqref{eq:count} contains a proper solution, then
\begin{equation}\label{eq:strong}
 N_{G,\pi,\cD}(X)
 \sim C_{G,\pi,\cD}
 X^{p/(|G|(p-1))}(\log X)^{b_V-1}
\end{equation}
for a finite positive constant $C_{G,\pi,\cD}$.
\end{theorem}
For $T=1$ and no local restrictions, our proof of
Theorem~\ref{thm:strong} simplifies the proof of the $p$-group
case over $\Q$ of Koymans and Pagano's theorem
\cite[Theorem~1.1]{KP2023}. Our arguments do not rely on their coordinate
parametrization. Instead it uses the abelian counting theorem of Alberts
and O'Dorney applied to a fibrewise argument.

The principal application concerns
$G_j=\GL_d(\Z/p^j\Z)$ for $j\geq1$, with
$m\geq2$ and a fixed residual representation
$\bar\rho:\GQ\twoheadrightarrow
G_1=\GL_d(\F_p)$. For odd $p$, every element of
order $p$ in $H_m=\ker(G_m\to G_1)$ belongs to
$V_m=\ker(G_m\to G_{m-1})$. This subgroup is
central in $H_m$ and is isomorphic to
$M_d(\F_p)$.

Write $N_{\bar\rho,m,\cD}(X)$ for the count in
\eqref{eq:count} with $G=G_m$, $H=H_m$, $T=G_1$,
and $\pi=\bar\rho$, where the quotient map
$G_m\twoheadrightarrow G_1$ is reduction modulo $p$.
Thus it counts surjective lifts of $\bar\rho$ satisfying
$\cD$ whose splitting fields have absolute discriminant
at most $X$.

\begin{corollary}\label{cor:GLintro}
Let $p$ be odd. If a surjective lift of
$\bar\rho$ to $G_m$ satisfying the finite local
conditions exists, then
\[
 N_{\bar\rho,m,\cD}(X)
 \sim C_{\bar\rho,m,\cD}
 X^{\alpha_m}(\log X)^{b_{\bar\rho}-1},
\]
where $\alpha_m=p/(|G_m|(p-1))$ and
$b_{\bar\rho}$ is the number of orbits on
$M_d(\F_p)\setminus\{0\}$ for the action
$\sigma\star A=\bar\chi_p(\sigma)^{-1}
\bar\rho(\sigma)A\bar\rho(\sigma)^{-1}$.
In particular, $b_{\bar\rho}$ is independent
of $m$.
\end{corollary}
Let us make some remarks on the nonemptiness hypothesis and how it relates to well established lifting theorems for Galois representations. Ramakrishna
\cite{Ramakrishna2002} developed a method for constructing
characteristic-zero lifts by allowing auxiliary ramification.
In dimension two, his large-image theorem
\cite[Theorem~1.1]{Ramakrishna2008} shows that, for $p\geq7$,
every surjective $\GL_2(\F_p)$-representation admits a lift
with image containing $\SL_2(\Z_p)$. A refined argument yields a lift surjective onto $\GL_2(\Z_p)$;
see Proposition~\ref{prop:seed}. Reduction modulo $p^m$
therefore removes the nonemptiness hypothesis from
Corollary~\ref{cor:GLintro}.

Related constructions were developed by Khare, Larsen
and Ramakrishna \cite{KLR2005}, who construct $p$-adic
lifts with prescribed Frobenius properties. Fakhruddin,
Khare and Patrikis \cite{FKP2021} subsequently established
lifting theorems for irreducible odd representations
valued in general reductive groups over totally real
fields, assuming sufficiently large residual
characteristic and suitable local lifts. Whenever a
lifting theorem supplies a surjective lift realizing
the prescribed local conditions, its reductions
provide the proper solutions required by
Corollary~\ref{cor:GLintro}.

\subsection*{Declarations}
\begin{description}
     \item[Conflict of interest] Not applicable; there is no conflict of interest to report.
    \item[Availability of data and materials] No data was generated or analyzed in obtaining the results in this article.
    \item[Funding] No funding was received during the preparation of this article.
    \item[Use of artificial intelligence]
The author used ChatGPT 6 Astra as an exploratory tool to study related papers and to assist in correcting mistakes in the article. It was not used to generate the mathematical ideas or the main results of the article.
\end{description}

\section{Preliminary facts}\label{sec:conventions}

In this short preliminary section we identify Alberts's logarithmic invariant, bound the number of
surjections defining a fixed field, and recall the tame discriminant
formula. Recall that $\alpha=p/(|G|(p-1))$, and write $a=\alpha^{-1}$. Let $\mathcal B_{\rho_0}$, $b_{\rho_0}(H)$ and $b_\pi$ be the invariants defined in the introduction.

\begin{lemma}\label{lem:albertslog}
If a proper solution $\rho_0$ exists, then
$\mathcal B_{\rho_0}=b_{\rho_0}(H)=b_\pi$.
\end{lemma}
\begin{proof}
Every nontrivial subgroup $N\trianglelefteq G$ contained in $H$
contains an element of order $p$, and all its elements have
$p$-power order. Thus $a(N)=a(H)$. If
$\varphi\equiv\rho_0\pmod N$, their conjugation actions on
$N$-conjugacy classes agree. Their twisted actions also agree,
so $b_\varphi(N)=b_{\rho_0}(N)$.

Put $K=\ker\bar\chi_p$. Since $\rho_0$ is surjective,
$\rho_0(K)$ is normal in $G$ and $G/\rho_0(K)$ is a quotient
of $\GQ/K$. Its order therefore divides $p-1$. The image of
the $p$-group $H$ in this quotient is trivial, so
$H\subseteq\rho_0(K)$.

Let $\Omega_N$ be the set of elements of order $p$ in $N$.
The action
\[
 \sigma\star x
 =\rho_0(\sigma)x^{\bar\chi_p(\sigma)^{-1}}
                         \rho_0(\sigma)^{-1}
\]
on $\Omega_H$ preserves $\Omega_N$. For every $h\in H$,
choose $\sigma\in K$ with $\rho_0(\sigma)=h$. The action
of this $\sigma$ is conjugation by $h$. In particular, each
$N$-conjugacy class in $\Omega_N$ lies in a single $\GQ$-orbit.
Consequently, passing to $N$-conjugacy classes induces a bijection
on $\GQ$-orbit sets, and
$b_{\rho_0}(N)=\#(\GQ\backslash\Omega_N)$.

Since $\Omega_N$ is an invariant subset of $\Omega_H$,
$b_{\rho_0}(N)\leq b_{\rho_0}(H)$. The subgroup $N=H$
attains equality. The two maxima defining
$\mathcal B_{\rho_0}$ therefore give $b_{\rho_0}(H)$.
On $H$-conjugacy classes, the action through $\rho_0$ agrees
with the action through $\pi$ defined in the introduction.
Thus $b_{\rho_0}(H)=b_\pi$.
\end{proof}

\begin{lemma}\label{lem:equivalence}
A field $F/\Q$ occurs as $F_\rho$ for at most $|\Aut(G)|$ of the
surjections in \eqref{eq:count}. 
\end{lemma}
\begin{proof}
Every surjection with kernel field $F$ induces an isomorphism
$\Gal(F/\Q)\simeq G$. Fix one such isomorphism $\iota$. Every other
one is uniquely $\gamma\circ\iota$ with $\gamma\in\Aut(G)$.
\end{proof}

\begin{lemma}\label{lem:disc}
Let $F/\Q$ be Galois of degree $g$. At a tamely ramified rational
prime $\ell$ with inertia order $e$,
\begin{equation}\label{eq:tamediscriminant}
 v_\ell(\Delta_F)=g(1-e^{-1}).
\end{equation}
For a proper solution of \eqref{eq:extension}, inertia at a ramified
prime $\ell\notin S$ is tame and cyclic of order $p^r$, with $r\geq1$.
In particular, $v_\ell(\Delta_{F_\rho})\geq a$.
\end{lemma}
\begin{proof}
The first assertion follows from
\cite[Corollary~4.16]{ConradDifferent}, since $F/\Q$ is Galois.

Now suppose that $\ell\notin S$ ramifies in $F_\rho$.
Since $L/\Q$ is unramified at $\ell$, we have
$\pi(I_\ell)=1$. The equality $q\circ\rho=\pi$ gives
$\rho(I_\ell)\subseteq H$.

The image of wild inertia has $\ell$-power order and is contained
in the $p$-group $H$. Since $\ell\ne p$, this image is trivial.
Thus $\rho(I_\ell)$ is a finite cyclic quotient of tame inertia.
It is nontrivial because $\ell$ ramifies, so its order is $p^r$
for some $r\geq1$. Applying \eqref{eq:tamediscriminant} gives
\[
 v_\ell(\Delta_{F_\rho})
 =|G|(1-p^{-r})
 \geq |G|(1-p^{-1})
 =a.
\]
\end{proof}

\section{A fixed-field upper bound}\label{sec:upper}
In this section, we bound the number of proper solutions with prescribed ramification
support. This gives the upper bound in Theorem~\ref{thm:weak}. 

Let $K$ be a number field and let $\Sigma$ be a finite set of its
finite places containing the places above $p$. Let $K_\Sigma$ be the maximal extension of $K$ unramified outside
$\Sigma$ and the infinite places.
Set $G_{K,\Sigma}=\Gal(K_\Sigma/K)$. Let $P_{K,\Sigma}$ be its maximal
pro-$p$ quotient, and put
$X_{K,\Sigma}=\Hom(G_{K,\Sigma},\F_p)=\Hom(P_{K,\Sigma},\F_p)$.
Here $\F_p$ is additive, with trivial action. Ramification at real
places is allowed.

For a positive squarefree integer $R$, let $\Sigma_R$ be obtained
from $\Sigma$ by adjoining the places above the prime divisors of
$R$. Write $\omega(R)$ for the number of these prime divisors, and
$d(P)$ for the minimum number of topological generators of a
pro-$p$ group $P$.

\begin{lemma}\label{lem:Frattini}
Let $P$ be a pro-$p$ group. If
$r=\dim_{\F_p}\Hom(P,\F_p)<\infty$, then $P$ is finitely
generated and $d(P)=r$.
\end{lemma}
\begin{proof}
For the trivial $P$-module $\F_p$, we have
$H^1(P,\F_p)=\Hom(P,\F_p)$. The assertion follows from \cite[Proposition~3.9.1]{NSW2008}.
\end{proof}

\begin{lemma}\label{lem:generators}
The group $P_{K,\Sigma}$ is finitely generated. If
$c_{K,\Sigma}=d(P_{K,\Sigma})$, then
\begin{equation}\label{eq:generatorbound}
 d(P_{K,\Sigma_R})
 \leq c_{K,\Sigma}+[K:\Q]\omega(R).
\end{equation}
\end{lemma}
\begin{proof}
By \cite[Theorem~8.3.20(i)]{NSW2008}, with the infinite
places included, the spaces $X_{K,\Sigma}$ and
$X_{K,\Sigma_R}$ are finite. Lemma~\ref{lem:Frattini}
therefore shows that the corresponding pro-$p$ groups
are finitely generated and that their generator ranks
equal the dimensions of these spaces.

Inflation identifies $X_{K,\Sigma}$ with a subspace of
$X_{K,\Sigma_R}$. Restriction to inertia induces an injection
\[
 X_{K,\Sigma_R}/X_{K,\Sigma}
 \hookrightarrow
 \bigoplus_{\mathfrak l\in\Sigma_R\setminus\Sigma}
       \Hom(I_{\mathfrak l},\F_p).
\]
Indeed, a character trivial on inertia at every new place is
unramified outside $\Sigma$ and the infinite places, and hence
factors through $G_{K,\Sigma}$.

Every new place has residue characteristic different from $p$.
Its wild inertia has trivial image in $\F_p$, and the maximal
pro-$p$ quotient of tame inertia is procyclic. Thus each summand
has dimension at most one. There are at most
$[K:\Q]\omega(R)$ new places, so
\[
\begin{aligned}
 d(P_{K,\Sigma_R})
 &=\dim_{\F_p}X_{K,\Sigma_R}\\
 &\leq \dim_{\F_p}X_{K,\Sigma}
       +\#(\Sigma_R\setminus\Sigma)\\
 &\leq c_{K,\Sigma}+[K:\Q]\omega(R).
\end{aligned}
\]
This proves \eqref{eq:generatorbound}.
\end{proof}
\begin{lemma}\label{lem:supportcount}
Put $A=|H|^{[L:\Q]}$. The number of proper solutions unramified
outside $S\cup\supp(R)$ is at most
\begin{equation}\label{eq:supportcount}
 C A^{\omega(R)},
\end{equation}
where $C$ depends only on the fixed data. If $V\subseteq H$ is
normal in $G$, the same assertion holds for $G/V$, with
$A_V=|H/V|^{[L:\Q]}\leq A$ in place of $A$.
\end{lemma}
\begin{proof}
Let $\Sigma$ consist of the finite places of $L$ above $S$. For
every solution under consideration, $F_\rho/L$ is an $H$-extension
unramified outside $\Sigma_R$ and the infinite places. Hence it is
the kernel field of a surjection $P_{L,\Sigma_R}\twoheadrightarrow H$.

A continuous homomorphism from a group with $d$ topological
generators to $H$ is determined by the $d$ generator images. Indeed,
two such homomorphisms agreeing on the generators agree on a dense
subgroup and therefore everywhere. Thus there are at most $|H|^d$
homomorphisms. Distinct kernel fields give distinct kernels, so
Lemma~\ref{lem:generators} bounds the number of possible fields by
\[
 |H|^{c_{L,\Sigma}+[L:\Q]\omega(R)}
 =|H|^{c_{L,\Sigma}}A^{\omega(R)}.
\]
This counts all $H$-extensions of $L$ with the stated ramification.
Requiring Galoisness over $\Q$ only decreases their number.
Lemma~\ref{lem:equivalence} bounds the number of surjections for
each remaining field by $|\Aut(G)|$, proving
\eqref{eq:supportcount}.

For $G/V$, the kernel over $L$ is $H/V$. The same proof applies
with $H/V$ in place of $H$. If $H/V=1$, the only quotient field is
$L$, so the assertion also holds in this case.
\end{proof}

\begin{proposition}\label{prop:upper}
The upper bound in Theorem~\ref{thm:weak} holds without a
nonemptiness hypothesis.
\end{proposition}
\begin{proof}
For a proper solution put
$Q(\rho)=\prod_{\ell\notin S,\,\ell\text{ ramified in }F_\rho}\ell$.
Lemma~\ref{lem:disc} gives $Q(\rho)^a\leq|\Delta_{F_\rho}|$.
Thus $|\Delta_{F_\rho}|\leq X$ implies
$Q(\rho)\leq Y=X^{1/a}$. Partitioning by $Q(\rho)$ and applying
Lemma~\ref{lem:supportcount} gives
\begin{equation}\label{eq:uppersquarefreesum}
 N_{G,\pi,\cD}(X)
 \leq C\sum_{n\leq Y}\mu^2(n)A^{\omega(n)},
\end{equation}
where $\mu$ is the M\"obius function.

For the positive integer $A$, let $\tau_A(n)$ count ordered
$A$-tuples of positive integers whose product is $n$. When $n$ is
squarefree, each prime factor is assigned to one of the $A$ entries,
so $\tau_A(n)=A^{\omega(n)}$. For all $n$, it follows that
$\mu^2(n)A^{\omega(n)}\leq\tau_A(n)$.

We prove by induction on $A$ that
\begin{equation}\label{eq:divisorsumupper}
 D_A(Y):=\sum_{n\leq Y}\tau_A(n)
 \ll_A Y(\log(2Y))^{A-1}
\end{equation}where $Y\geq 1$. For $A=1$, this is $\lfloor Y\rfloor\leq Y$. If $A\geq2$, the
convolution identity $\tau_A=1*\tau_{A-1}$ and the inductive bound
give
\begin{align*}
 D_A(Y)
 &=\sum_{m\leq Y}D_{A-1}(Y/m)\\
 &\ll_A Y\sum_{m\leq Y}
           \frac{(\log(2Y/m))^{A-2}}m\\
 &\ll_A Y(\log(2Y))^{A-2}
           \sum_{m\leq Y}\frac1m\\
 &\ll_A Y(\log(2Y))^{A-1}.
\end{align*}
Here $\sum_{m\leq Y}m^{-1}\leq1+\log Y\ll\log(2Y)$.
This proves \eqref{eq:divisorsumupper}.

Combining \eqref{eq:uppersquarefreesum} and
\eqref{eq:divisorsumupper}, and using $1/a=\alpha$ and
$\log(2X^{1/a})\ll_a\log(X)$, yields
\[
 N_{G,\pi,\cD}(X)
 \ll X^\alpha(\log(X))^{A-1}.
\]
Since $A-1=B$, this is the asserted upper bound.
\end{proof}

\section{Abelian fibers and the lower bound}\label{sec:abelian}
In this section, we parametrize lifts with an elementary abelian kernel in terms of Galois
cocycles and apply the counting results of Alberts and O'Dorney.
Choosing such a kernel inside $Z(H)$ then gives the lower bound
in Theorem~\ref{thm:weak}.
Let $V$ be any nonzero $G$-normal elementary
abelian subgroup of $Z(H)$. Conjugation
on $V$ factors through $T$, so $\pi$ makes $V$ a Galois module.
We set \[b(V)=\#(\GQ\backslash(V(-1)\setminus\{0\})).\]
This equals $b_V$ when $V$ is the subgroup in \eqref{eq:V}.

Let $q_V:G/V\twoheadrightarrow T$ be the map induced by $q$.
Fix a surjection $\psi:\GQ\twoheadrightarrow G/V$ satisfying
$q_V\circ\psi=\pi$. Define $N_\psi(X)$ to be the number of
surjections $\rho$ counted by \eqref{eq:count} whose composition
with the quotient map $G\to G/V$ equals $\psi$.

\begin{lemma}\label{lem:twistparam}
Let $\rho_0:\GQ\to G$ lift $\psi$. The assignment
\begin{equation}\label{eq:twisting}
 f\longmapsto\rho_f
 \quad \text{defined by}\quad\rho_f(\sigma)=f(\sigma)\rho_0(\sigma),
\end{equation}
is a bijection from $Z^1(\Q,V)$ to the lifts of $\psi$. It induces
a bijection from $H^1(\Q,V)$ to their $V$-conjugacy classes.
Every class contains
\begin{equation}\label{eq:coboundaryfactor}
 |B^1(\Q,V)|=\frac{|V|}{|V^{\GQ}|}
\end{equation}
actual homomorphisms. These assertions also hold locally upon replacing $\GQ$ by any decomposition group.
\end{lemma}
\begin{proof}
The proof is straightforward and thus is omitted.
\end{proof}

\begin{proposition}\label{prop:AO}
If $\psi$ has a surjective lift satisfying the local conditions,
then there is a constant $c_\psi>0$ such that
\begin{equation}\label{eq:AO}
 N_\psi(X)\sim c_\psi X^\alpha(\log X)^{b(V)-1}.
\end{equation}
Otherwise $N_\psi(X)=0$ for every $X$.
\end{proposition}
\begin{proof}
Choose a surjective lift $\rho_0$ satisfying the local conditions.
We apply the Alberts--O'Dorney theorem
\cite[Theorem~1.1 and Corollary~1.2]{AOcorrected2023}.
We check the local conditions, the ordering, and surjectivity.

For $v\in S$, let $\mathcal L_v$ be the subset of
$H^1(\Q_v,V)$ consisting of the classes whose twists of
$\rho_0|_{G_{\Q_v}}$ belong to $\cD_v$. This is well defined since
changing a cocycle by a coboundary conjugates its twist by an
element of $V\subset H$. For $v\notin S$, take
$\mathcal L_v=H^1(\Q_v,V)$. Let $H^1_{\mathcal L}(\Q,V)$
denote the global classes satisfying these restrictions.

Set $g=|G|$, and let $A_f$ be the degree-$g$ \'etale algebra associated
to $\rho_f$ in the regular permutation representation. Define
$D([f])=|\disc(A_f)|$. Conjugation does not change $A_f$, so this
depends only on $[f]$. To describe it explicitly, set $U_f=\rho_f(\GQ)$ and
$K_f=\overline\Q^{\ker\rho_f}$. The action of $U_f$ on $G$ is
free, with $g/|U_f|$ orbits. We find that
\[
 A_f\simeq\prod_{j=1}^{g/|U_f|}K_f,\] and consequently,
\[D([f])=|\Delta_{K_f}|^{g/|U_f|}.
\]

Enlarge $S$ to a finite set $S_0$ containing the primes ramified
in $\rho_0$. For $\ell\notin S_0$, both $\rho_0$ and $V$ are
unramified, and $\ell\ne p$. Hence
$\rho_f(I_\ell)=f(I_\ell)\subset V$. Wild inertia has trivial
image in $V$. Its nontrivial tame image is cyclic of order $p$.
Such an inertia generator acts on $G$ as $g/p$ cycles of length
$p$. The tame discriminant formula gives
$v_\ell(D([f]))=a$ for a ramified class and $0$ for an
unramified class. Thus the minimum exponent in the counting
theorem is $a=\alpha^{-1}$.

We also compute its logarithmic exponent. Inflation--restriction
at $\ell\notin S_0$ gives
\[
 0\longrightarrow H^1_{\mathrm{ur}}(\Q_\ell,V)
 \longrightarrow H^1(\Q_\ell,V)
 \longrightarrow V(-1)^{\operatorname{Frob}_\ell}
 \longrightarrow0.
\]
Indeed, inertia acts trivially on $V$, its maximal pro-$p$ tame
quotient is $\Z_p(1)$, and the unramified quotient has
$p$-cohomological dimension one. The inertia value $w$ satisfies
$\operatorname{Frob}_\ell(w)=\ell w$, which gives the indicated
inverse cyclotomic twist.

Every inertia value has $|H^1_{\mathrm{ur}}(\Q_\ell,V)|$
preimages. This kernel is $V/(\operatorname{Frob}_\ell-1)V$,
whose order is $|V^{\operatorname{Frob}_\ell}|
=|H^0(\Q_\ell,V)|$. The normalized local factor is consequently
\[
 \frac{1}{|H^0(\Q_\ell,V)|}
 \sum_{[f_\ell]\in H^1(\Q_\ell,V)}
       \ell^{-s v_\ell(D_\ell([f_\ell]))}
 =1+\bigl(|V(-1)^{\operatorname{Frob}_\ell}|-1\bigr)
                                                    \ell^{-as}.
\]
Here $D_\ell$ is the local discriminant formed by twisting
$\rho_0|_{G_{\Q_\ell}}$.

The action on $V(-1)$ factors through
$\Gamma=\Gal(L(\mu_p)/\Q)$. Thus these factors are Frobenian.
The logarithmic parameter of the counting theorem is the
Chebotarev average of their coefficients at $\ell^{-as}$.
Burnside's lemma identifies it with
\[
 \frac{1}{|\Gamma|}\sum_{\gamma\in\Gamma}
                \bigl(|V(-1)^\gamma|-1\bigr)=b(V).
\]

Theorem~1.1 of \cite{AOcorrected2023} now gives a constant
$C_\psi>0$ such that
\[
 \#\{[f]\in H^1_{\mathcal L}(\Q,V):D([f])\leq X\}
 \sim C_\psi X^\alpha(\log X)^{b(V)-1}.
\]
Since the chosen $\rho_0$ is surjective,
\cite[Corollary~1.2(i)(a)]{AOcorrected2023} states that the
proportion of these classes whose twists are surjective converges
to a positive number $\vartheta_\psi$. 

Surjectivity and the local conditions are invariant under
$V$-conjugation. Apply Lemma~\ref{lem:twistparam} to convert the
count of surjective cohomology classes to actual homomorphisms.
This gives \eqref{eq:AO} with
$c_\psi=|V|\vartheta_\psi C_\psi/|V^{\GQ}|>0$.
If there is no surjective lift compatible with local conditions, the defining set for
$N_\psi(X)$ is empty.
\end{proof}

\begin{lemma}\label{lem:minimalV}
There is a nonzero $G$-normal elementary abelian subgroup of
$Z(H)$.
\end{lemma}
\begin{proof}
The proof of this lemma is straightforward and thus is left to the reader.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:weak}]
Choose a compatible proper solution $\rho_0$, and choose $V$ as
in Lemma~\ref{lem:minimalV}. Put $\psi=\rho_0\bmod V$.
Every proper lift of $\psi$ has quotient $\pi$, so
Proposition~\ref{prop:AO} gives
\[
 N_{G,\pi,\cD}(X)\geq N_\psi(X)
 \sim c_\psi X^\alpha(\log X)^{b(V)-1}.
\]
The set $V(-1)\setminus\{0\}$ is nonempty, so $b(V)\geq1$.
Take $b=b(V)$ and $c=c_\psi/2$ for all sufficiently large $X$.

Together with Proposition~\ref{prop:upper}, the lower bound gives
$\log N_{G,\pi,\cD}(X)=\alpha\log X+O(\log\log(X))$.
Divide by $\log X$ to obtain the stated limit.
\end{proof}

\section{A uniform estimate for abelian fibers}\label{sec:uniform}

In this section, we prove an upper bound for $N_\psi(X)$ whose constant is
independent of $\psi$. 
Assume the hypothesis of Theorem~\ref{thm:strong}, and use $V$ from
\eqref{eq:V}. In particular, $V$ is normal in $G$, is elementary
abelian, and is centralized by $H$. Its $\GQ$-action therefore
depends only on $\pi$. Set
\begin{equation}\label{eq:ap}
 a'=|G|(1-p^{-2})
 \quad\text{and}\quad
 \frac{a'}a=1+\frac1p.
\end{equation}
All constants in this section may depend on the fixed data and on
$S$, but not on the quotient representation $\psi$.
We let $G_{\Q,S}$ be the Galois group of the maximal extension
of $\Q$ unramified at all finite primes outside $S$.

\begin{lemma}\label{lem:finiteH1}
The group $Z^1(G_{\Q,S},V)$ is finite.
\end{lemma}
\begin{proof}
Since $S$ is finite, $p\in S$, and $V$ is a finite
$p$-primary $G_{\Q,S}$-module,
\cite[Theorem~8.3.20(i)]{NSW2008} shows that
$H^1(G_{\Q,S},V)$ is finite.

The coboundary group $B^1(G_{\Q,S},V)$ is an image of $V$,
so it is finite. Since
$H^1(G_{\Q,S},V)=Z^1(G_{\Q,S},V)/B^1(G_{\Q,S},V)$,
the cocycle group is also finite.
\end{proof}

For each finite $\ell\notin S$, choose an arithmetic Frobenius
$\phi_\ell$ in the fixed decomposition group. Also choose
$\tau_\ell\in I_\ell$ whose image generates the $\Z_p$-quotient
of tame inertia. Since $\ell\ne p$, every continuous homomorphism
$I_\ell\to H$ kills wild inertia and factors through this
procyclic quotient. It is therefore determined by the image of
$\tau_\ell$.

In the tame quotient of the decomposition group, conjugation by
$\phi_\ell$ sends an inertia element to its $\ell$th power.
We use this relation only after applying a representation that
kills wild inertia. The inertia action on $V$ is trivial. Define
\begin{equation}\label{eq:nell}
 W_\ell=\{v\in V:\phi_\ell(v)=\ell v\},
 \quad n_\ell=|W_\ell|-1.
\end{equation}
Since $\bar\chi_p(\phi_\ell)=\ell\bmod p$, the number $n_\ell$
is the number of fixed points of $\phi_\ell$ on
$V(-1)\setminus\{0\}$.

\begin{lemma}\label{lem:squarefree}
For every $Y\geq1$,
\begin{equation}\label{eq:squarefree}
 \sum_{\substack{Q\leq Y\\Q\text{ squarefree}\\(Q,S)=1}}
       \prod_{\ell\mid Q}n_\ell
 \ll Y(\log(2Y))^{b_V-1}.
\end{equation}
Here $(Q,S)=1$ means that no finite prime in $S$ divides $Q$.
The summand for $Q=1$ is one.
\end{lemma}
\begin{proof}
Put $E=L(\mu_p)$ and $\Gamma=\Gal(E/\Q)$. The action on
$V(-1)$ factors through $\Gamma$, and every prime ramified in
$E$ belongs to $S$. Decompose the finite $\Gamma$-set as
\[
 V(-1)\setminus\{0\}
 =\coprod_{j=1}^{b_V}\Gamma/J_j,
\]
and put $E_j=E^{J_j}$. These fields remain fixed throughout the
argument.

Let $a_K(n)$ be the number of nonzero integral ideals of a number
field $K$ with absolute norm $n$. For $\ell\notin S$, the cycles
of $\phi_\ell$ on $\Gamma/J_j$ correspond to the primes of
$E_j$ above $\ell$. Their lengths are the residue degrees.
Thus a fixed point corresponds to a prime ideal of norm $\ell$,
and
\begin{equation}\label{eq:primecoefficient}
 n_\ell=\sum_{j=1}^{b_V}a_{E_j}(\ell).
\end{equation}

For fixed $K$, put $A_K(Y)=\sum_{n\leq Y}a_K(n)$. The
ideal-counting estimate is $A_K(Y)\ll_K Y$; see
\cite{Neukirch1999}. Partial summation gives
\begin{equation}\label{eq:idealharmonicsum}
 \sum_{n\leq Y}\frac{a_K(n)}n
 =\frac{A_K(Y)}Y+\int_1^Y\frac{A_K(t)}{t^2}\,dt
 \ll_K\log(2Y).
\end{equation}

For $1\leq r\leq b_V$, let
$c_r=a_{E_1}*\cdots*a_{E_r}$, where $*$ denotes Dirichlet
convolution. We claim that
\begin{equation}\label{eq:idealconvolution}
 \sum_{n\leq Y}c_r(n)\ll Y(\log(2Y))^{r-1}.
\end{equation}
For $r=1$ this is the ideal-counting estimate. Suppose $r\geq2$
and that the assertion holds for $r-1$. Then
\begin{align*}
 \sum_{n\leq Y}c_r(n)
 &=\sum_{m\leq Y}a_{E_r}(m)
                  \sum_{n\leq Y/m}c_{r-1}(n)\\
 &\ll Y\sum_{m\leq Y}\frac{a_{E_r}(m)}m
                  (\log(2Y/m))^{r-2}\\
 &\leq Y(\log(2Y))^{r-2}
                  \sum_{m\leq Y}\frac{a_{E_r}(m)}m\\
 &\ll Y(\log(2Y))^{r-1}.
\end{align*}
The last estimate is \eqref{eq:idealharmonicsum}. This proves
\eqref{eq:idealconvolution} by induction.

The functions $a_{E_j}$ are nonnegative and multiplicative.
Their convolution is therefore nonnegative and multiplicative.
By \eqref{eq:primecoefficient},
$c_{b_V}(\ell)=n_\ell$ for $\ell\notin S$. Hence
$c_{b_V}(Q)=\prod_{\ell\mid Q}n_\ell$ for every squarefree
$Q$ prime to $S$. The sum in \eqref{eq:squarefree} is at most
$\sum_{n\leq Y}c_{b_V}(n)$, and
\eqref{eq:idealconvolution} proves the lemma.
\end{proof}

For a surjection $\psi:\GQ\twoheadrightarrow G/V$ above $\pi$,
write
\begin{equation}\label{eq:Rpsi}
 R(\psi)=\prod_{\substack{\ell\notin S\\
                         \psi(I_\ell)\ne1}}\ell.
\end{equation}
This is squarefree and finite. As in Section~\ref{sec:abelian},
$N_\psi(X)$ counts the proper lifts of $\psi$ satisfying the
prescribed local conditions and the discriminant bound.

\begin{proposition}\label{prop:uniform}
There is a constant $C$ such that, for every $\psi$ and every
$X\geq2$,
\begin{equation}\label{eq:uniform}
 N_\psi(X)\leq
 C|V|^{\omega(R(\psi))}R(\psi)^{-a'/a}
 X^{1/a}(\log(X))^{b_V-1}.
\end{equation}
The constant is independent of $\psi$ and of its restrictions at
the places in $S$.
\end{proposition}
\begin{proof}
Write $R=R(\psi)$. For a lift $\rho$ counted by $N_\psi(X)$,
put
\[
 Q(\rho)=\prod_{\substack{\ell\notin S, \ell\nmid R\\
                         \rho(I_\ell)\ne1}}\ell.
\]
Then $Q(\rho)$ is squarefree and prime to $R$. By
Lemma~\ref{lem:disc}, each inertia image outside $S$ is a cyclic
$p$-subgroup of $H$ generated by $\rho(\tau_\ell)$.

If $\ell\mid R$, the image of $\rho(\tau_\ell)$ in $G/V$
is nontrivial. Thus $\rho(\tau_\ell)\notin V$. Every element
of order $p$ in $H$ belongs to $V$, so
$\operatorname{ord}(\rho(\tau_\ell))\geq p^2$. The tame
discriminant formula gives
$v_\ell(\Delta_{F_\rho})\geq |G|(1-p^{-2})=a'$.

If $\ell\mid Q(\rho)$, the inertia image is a nontrivial cyclic
subgroup of $V$. It has order $p$, so
$v_\ell(\Delta_{F_\rho})=a$. Consequently,
\begin{equation}\label{eq:gapdisc}
 |\Delta_{F_\rho}|\geq R^{a'}Q(\rho)^a.
\end{equation}
If $R^{a'}>X$, no lift is counted. Otherwise, set
\begin{equation}\label{eq:Yuniform}
 Y=(X/R^{a'})^{1/a}\geq1.
\end{equation}
Every counted lift satisfies $Q(\rho)\leq Y$.

Fix a possible value $Q$ of $Q(\rho)$. We first count the tuples
$(\rho(\tau_\ell))_{\ell\notin S}$. For $\ell\mid R$, the
element $\psi(\tau_\ell)$ is fixed. Its inverse image under
$G\to G/V$ has $|V|$ elements, so there are at most $|V|$
choices for $\rho(\tau_\ell)$.

For $\ell\nmid R$ outside $S$, put
$v_\ell=\rho(\tau_\ell)\in V$, using additive notation.
The representation $\rho$ kills wild inertia at $\ell$.
Applying it to the relation in the tame quotient gives
\[
 \rho(\phi_\ell)\rho(\tau_\ell)\rho(\phi_\ell)^{-1}
 =\rho(\tau_\ell)^\ell.
\]
Conjugation on $V$ factors through $\pi$, so this identity says
$\phi_\ell(v_\ell)=\ell v_\ell$. Thus $v_\ell\in W_\ell$.
It has at most $n_\ell$ choices if $\ell\mid Q$, and is zero
if $\ell\nmid QR$. The number of possible tuples is therefore
at most
\begin{equation}\label{eq:inertiatuplebound}
 |V|^{\omega(R)}\prod_{\ell\mid Q}n_\ell.
\end{equation}

Fix one tuple and one lift $\rho_1$ having that tuple, if a lift
exists. By Lemma~\ref{lem:twistparam}, every other lift $\rho_2$ of
$\psi$ determines a unique $f\in Z^1(\Q,V)$ satisfying
$\rho_2(\sigma)=f(\sigma)\rho_1(\sigma)$ for all $\sigma\in\GQ$. The module action here is the fixed
action through $\pi$; it does not depend on $\psi$ or $\rho_1$.

Equal tuples give $f(\tau_\ell)=0$ for every $\ell\notin S$.
Since inertia acts trivially on $V$, the restriction of $f$ to
$I_\ell$ is a homomorphism. It kills wild inertia, whose finite
quotients have $\ell$-power order, and factors through the
$\Z_p$-quotient of tame inertia. Since $\tau_\ell$ generates
that quotient, $f|_{I_\ell}=0$.

Let $K_S$ be the kernel of $\GQ\to G_{\Q,S}$. The action on
$V$ factors through $G_{\Q,S}$. If $i\in I_\ell$ and
$\sigma\in\GQ$, the cocycle identity therefore gives
\[
 f(\sigma i\sigma^{-1})
 =f(\sigma)+\sigma f(i)+\sigma i f(\sigma^{-1})
 =\sigma f(i)=0.
\]
Here the first and last terms cancel because $i$ acts trivially
on $V$. The restriction $f|_{K_S}$ is a homomorphism. The group
$K_S$ is the closed normal subgroup generated by the inertia
groups outside $S$, so continuity implies $f|_{K_S}=0$.
Thus $f$ descends to $Z^1(G_{\Q,S},V)$.

It follows that each tuple occurs for at most
$C_S:=|Z^1(G_{\Q,S},V)|$ global lifts. This is finite by
Lemma~\ref{lem:finiteH1}. The estimate counts all lifts of
$\psi$ having the tuple, so it also applies after imposing
surjectivity, the local conditions, and the discriminant bound.

By \eqref{eq:inertiatuplebound},
\begin{equation}\label{eq:uniformbeforeweighted}
 N_\psi(X)\leq C_S|V|^{\omega(R)}
 \sum_{\substack{Q\leq Y\\Q\text{ squarefree}\\(Q,RS)=1}}
       \prod_{\ell\mid Q}n_\ell.
\end{equation}
Dropping the coprimality condition with $R$ and applying
Lemma~\ref{lem:squarefree} gives
\[
 N_\psi(X)\ll |V|^{\omega(R)}
 R^{-a'/a}X^{1/a}(\log(2Y))^{b_V-1}.
\]
Since $1\leq Y\leq X^{1/a}$, we have
$\log(2Y)\leq \max\{1,a^{-1}\}\log(X)$. Finally,
$b_V\geq1$ because $V\ne0$. This proves \eqref{eq:uniform}.
\end{proof}

\section{Summing the fibers}\label{sec:sum}
In this section, we use the uniform estimate from Section~\ref{sec:uniform}
to prove Theorem~\ref{thm:strong}.
\begin{proof}[Proof of Theorem~\ref{thm:strong}]
The subgroup $V$ in \eqref{eq:V} satisfies the hypotheses of
Proposition~\ref{prop:uniform}. Indeed, its elements are central in
$H$, so $(vw)^p=v^pw^p=1$ for $v,w\in V$. It is therefore an
abelian subgroup of exponent $p$. Cauchy's theorem shows that it is
nontrivial. Every automorphism of $H$ preserves $V$, and $H$ is
normal in $G$, so $V$ is normal in $G$. It contains every element
of order $p$ in $H$.

Let $\cP$ be the set of surjections
$\psi:\GQ\twoheadrightarrow G/V$ whose further quotient is
$\pi$. For each squarefree positive integer $R$,
Lemma~\ref{lem:supportcount}, applied with kernel $H/V$, gives
\begin{equation}\label{eq:quotientsupportbound}
 \#\{\psi\in\cP:R(\psi)=R\}
 \leq C_0 A_0^{\omega(R)},
\end{equation}
where $C_0$ and $A_0\geq1$ are independent of $R$. If $H=V$,
then $\cP=\{\pi\}$ and we take $A_0=1$. Every $\psi$ is
ramified at only finitely many primes, so $R(\psi)$ is finite.
There are finitely many integers $R\leq Z$, and
\eqref{eq:quotientsupportbound} bounds each corresponding set.
Consequently $\cP$ is countable and
$\{\psi\in\cP:R(\psi)\leq Z\}$ is finite for every $Z$.

Every representation counted by \eqref{eq:count} has a unique
quotient modulo $V$. Hence
\begin{equation}\label{eq:sum}
 N_{G,\pi,\cD}(X)=\sum_{\psi\in\cP}N_\psi(X).
\end{equation}
For each fixed $X$, this sum has only finitely many nonzero terms,
since the left side counts finitely many representations.
Proposition~\ref{prop:AO} gives
\begin{equation}\label{eq:normalizedfiberlimit}
 \lim_{X\to\infty}
 \frac{N_\psi(X)}{X^{1/a}(\log X)^{b_V-1}}=c_\psi.
\end{equation}
Here $c_\psi=0$ for an empty fiber, and $c_\psi>0$ whenever
the fiber has a proper solution satisfying the local conditions.
The action on $V$ factors through $\pi$, so the integer $b_V$
is the same in every fiber.

For $X\geq e$, write
$F_\psi(X)=N_\psi(X)/(X^{1/a}(\log X)^{b_V-1})$.
Proposition~\ref{prop:uniform} and $a'/a=1+1/p$ give
\begin{equation}\label{eq:normalizedmajorant}
 0\leq F_\psi(X)
 \leq C_1\frac{|V|^{\omega(R(\psi))}}
                   {R(\psi)^{1+1/p}}
 =:M_\psi.
\end{equation}
The constant is independent of $X$ and $\psi$: the only additional
factor after normalization is
$(\log(X)/\log X)^{b_V-1}$, which is bounded for $X\geq e$.

Grouping by $R(\psi)$ and using
\eqref{eq:quotientsupportbound}, we obtain
\begin{equation}\label{eq:convergence}
 \sum_{\psi\in\cP}M_\psi
 \leq C_2\sum_{R\text{ squarefree}}
       \frac{(A_0|V|)^{\omega(R)}}{R^{1+1/p}}
 =C_2\prod_\ell
       \left(1+\frac{A_0|V|}{\ell^{1+1/p}}\right)<\infty.
\end{equation}
To justify the last two assertions, expand the product over a finite
set of primes. Its terms are exactly those squarefree integers
supported on that set. Increasing these finite sets gives the
displayed equality by monotone convergence. The logarithm of each
finite product is at most
$A_0|V|\sum_\ell\ell^{-1-1/p}$, which is finite because it is
bounded by $A_0|V|\sum_{n\geq2}n^{-1-1/p}$.

Taking limits in \eqref{eq:normalizedmajorant} gives
$0\leq c_\psi\leq M_\psi$. Thus the sum
$C_{G,\pi,\cD}:=\sum_{\psi\in\cP}c_\psi$ converges.
We verify the passage to the limit in \eqref{eq:sum}.
Given $\varepsilon>0$, choose $Z$ with
$\sum_{R(\psi)>Z}M_\psi<\varepsilon$.
For the finite set of $\psi$ satisfying $R(\psi)\leq Z$,
\eqref{eq:normalizedfiberlimit} implies
\[
 \lim_{X\to\infty}
 \sum_{R(\psi)\leq Z}\bigl(F_\psi(X)-c_\psi\bigr)=0.
\]
For every $X\geq e$, the two tails are bounded by
$\sum_{R(\psi)>Z}F_\psi(X)<\varepsilon$ and
$\sum_{R(\psi)>Z}c_\psi<\varepsilon$. Therefore
\[
 \left|\sum_{\psi\in\cP}F_\psi(X)-C_{G,\pi,\cD}\right|
 \leq
 \left|\sum_{R(\psi)\leq Z}
          \bigl(F_\psi(X)-c_\psi\bigr)\right|
 +2\varepsilon.
\]
First let $X\to\infty$, and then let $\varepsilon\to0$.
Together with \eqref{eq:sum}, this proves
\[
 \lim_{X\to\infty}
 \frac{N_{G,\pi,\cD}(X)}{X^{1/a}(\log X)^{b_V-1}}
 =C_{G,\pi,\cD}.
\]

Finally, the proper solution assumed in the theorem has a quotient
$\psi_0\in\cP$ with a nonempty proper-lift fiber satisfying the
local conditions. Proposition~\ref{prop:AO} gives $c_{\psi_0}>0$.
Hence $C_{G,\pi,\cD}\geq c_{\psi_0}>0$, which proves
\eqref{eq:strong}.

Lemma~\ref{lem:albertslog} gives
$b_V=b_\pi=\mathcal B_{\rho_0}$ for every proper solution
$\rho_0$. Thus the logarithmic exponent agrees with
\eqref{eq:alberts-prediction}.
\end{proof}

\section{General linear congruence groups}\label{sec:GL}
In this section, we give an application to the asymptotic counting of lifts
of Galois representations. We retain the notation of Corollary~\ref{cor:GLintro}. For
$1\leq r\leq m$, put $K_r=\ker(G_m\to G_r)$, and set
$K_r=1$ for $r\geq m$. Thus $K_1=H_m$ and $K_m=1$.

\begin{lemma}\label{lem:congruencelayers}
For $1\leq r<m$, the map
\begin{equation}\label{eq:layers}
 \begin{split}
 K_r/K_{r+1}&\longrightarrow M_d(\F_p),\\
 (I_d+p^rA)K_{r+1}&\longmapsto A\bmod p
 \end{split}
\end{equation}
is an isomorphism of groups, where the target is additive.
Conjugation on this quotient factors through $G_1$ and is
given by $A\mapsto\bar gA\bar g^{-1}$ for $g\in G_m$.
Moreover, for $r,s\geq1$ one has
\begin{equation}\label{eq:congruencecommutators}
 [K_r,K_s]\subseteq K_{r+s}.
\end{equation}
In particular, $H_m$ is a nontrivial $p$-group of order
$p^{d^2(m-1)}$, and $V_m=K_{m-1}$ is elementary abelian
and central in $H_m$.
\end{lemma}
\begin{proof}
The proof is an exercise which is left to the reader.
\end{proof}

\begin{lemma}\label{lem:matrixorder}
Suppose that $p$ is odd. If $g\in H_m$ is nontrivial
and $g=I_d+p^rA$ with $1\leq r<m$ and
$A\not\equiv0\pmod p$, then
$\operatorname{ord}(g)=p^{m-r}$. Consequently,
$\{h\in H_m:h^p=1\}=V_m$.
\end{lemma}
\begin{proof}
Choose a lift $\widetilde A\in M_d(\Z_p)$, and put
$\widetilde g=I_d+p^r\widetilde A$. The binomial
formula applies because every term is a power of the
same matrix. It gives
\[
 \widetilde g^p
 =I_d+p^{r+1}\widetilde A
  +\sum_{j=2}^{p-1}\binom pj p^{rj}\widetilde A^j
  +p^{rp}\widetilde A^p.
\]
For $2\leq j\leq p-1$, the corresponding term is
divisible entrywise by $p^{1+rj}$, hence by $p^{r+2}$.
The last term is also divisible by $p^{r+2}$, since
$rp\geq r+2$ for odd $p$ and $r\geq1$. Therefore
\begin{equation}\label{eq:exactmatrixpower}
 \widetilde g^p=I_d+p^{r+1}A_1.
\end{equation}
Here $A_1\equiv\widetilde A\pmod p$, so $A_1$
has an entry prime to $p$.

The same calculation can now be applied to
$I_d+p^{r+1}A_1$. Induction gives matrices
$A_t\in M_d(\Z_p)$ such that
$\widetilde g^{p^t}=I_d+p^{r+t}A_t$ and
$A_t\equiv\widetilde A\pmod p$ for every $t\geq0$.
Thus the least valuation of an entry of
$\widetilde g^{p^t}-I_d$ is exactly $r+t$.

Reduction modulo $p^m$ gives
$g^{p^{m-r}}=I_d$ and
$g^{p^{m-r-1}}\neq I_d$.
The order of $g$ divides $p^{m-r}$ and does not divide
$p^{m-r-1}$, so it is $p^{m-r}$. Every nonidentity
element of $H_m$ admits such an expression by choosing
$r$ to be the least valuation of an entry of $g-I_d$.
It has order $p$ precisely when $r=m-1$.
Adjoining the identity proves the final assertion.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:GLintro}]
Apply Theorem~\ref{thm:strong} to the reduction map
$G_m\to G_1$ and the fixed quotient $\bar\rho$.
Lemma~\ref{lem:congruencelayers} shows that its kernel
$H_m$ is a nontrivial $p$-group. By
Lemma~\ref{lem:matrixorder}, its elements of order
dividing $p$ form $V_m$. This subgroup centralizes
$H_m$ by Lemma~\ref{lem:congruencelayers}.
The assumed proper solution satisfies the prescribed
local conditions, so the nonemptiness hypothesis of
Theorem~\ref{thm:strong} holds.

Under the identification in \eqref{eq:layers},
conjugation on $V_m$ is the action
$A\mapsto\bar\rho(\sigma)A\bar\rho(\sigma)^{-1}$.
After the inverse cyclotomic twist, it is exactly the
action defining $b_{\bar\rho}$ in
Corollary~\ref{cor:GLintro}. Theorem~\ref{thm:strong}
therefore gives the asserted asymptotic with a positive
constant and exponent $p/(|G_m|(p-1))$.
The twisted action depends on $\bar\rho$ and
$\bar\chi_p$, and hence its orbit number is independent
of $m$.
\end{proof}

\section{An application in dimension two}\label{sec:ram}

We use Ramakrishna's large-image theorem
\cite[Theorem~1.1]{Ramakrishna2008} to construct surjective
lifts of $\bar\rho$ to $\GL_2(\Z_p)$ when $d=2$ and $p\geq7$. Reduction modulo $p^m$ then removes the
nonemptiness hypothesis from Corollary~\ref{cor:GLintro} for any finite local conditions
satisfied by these reductions.

\begin{lemma}\label{lem:SLperfect}
Let $p\geq5$. The group $\SL_2(\Z_p)$ is generated by the matrices
\[
 u(t)=\begin{pmatrix}1&t\\0&1\end{pmatrix}
 \quad\text{and}\quad
 v(t)=\begin{pmatrix}1&0\\t&1\end{pmatrix}
\]
for $t\in\Z_p$ and equals its commutator subgroup.
\end{lemma}
\begin{proof}
For $a\in\Z_p^\times$, we find that
\[
 w(a)=u(a)v(-a^{-1})u(a)
     =\begin{pmatrix}0&a\\-a^{-1}&0\end{pmatrix}.
\]
Thus $w(a)w(-1)=\operatorname{diag}(a,a^{-1})$ belongs to the
subgroup generated by the elementary matrices.

Let $A=\begin{pmatrix}a&b\\c&d\end{pmatrix}\in\SL_2(\Z_p)$.
If $a$ is a unit, then $ad-bc=1$ gives
\[
 A=v(c/a)\begin{pmatrix}a&0\\0&a^{-1}\end{pmatrix}u(b/a).
\]
If $a$ is not a unit, $c$ must be a unit. The upper left entry of
$w(1)A$ is then a unit, so the preceding factorization applies to
$w(1)A$. Since $w(1)$ and its inverse belong to the generated
subgroup, so does $A$.

Put $D=\operatorname{diag}(2,2^{-1})$ and use the convention
$[x,y]=xyx^{-1}y^{-1}$. Direct calculation gives $[D,u(t)]=u(3t)$ and $[D,v(t)]=v(-3t/4)$. The elements $3$ and $4$ are units in $\Z_p$. Consequently,
$u(t)=[D,u(t/3)]$ and $v(t)=[D,v(-4t/3)]$. Every generator is a
commutator, which proves the assertion.
\end{proof}
In the result below, no parity assumption on $\det\bar\rho$
is required.
\begin{theorem}[Ramakrishna {\cite[Theorem~1.1]{Ramakrishna2008}}]
\label{thm:Ramakrishna}
Let $p\geq7$, and let $\bar\rho:\GQ\to\GL_2(\F_p)$ be a
continuous representation whose image contains $\SL_2(\F_p)$.
Put $\mathcal A=\Z_p[[T_1,T_2,\ldots]]$. Then $\bar\rho$
admits a continuous lift
$\widetilde r:\GQ\to\GL_2(\mathcal A)$ whose image contains
$\SL_2(\mathcal A)$.
\end{theorem}

\begin{proposition}\label{prop:seed}
Suppose that $d=2$ and $p\geq7$. Then $\bar\rho$ admits a continuous
surjective lift $\rho_\infty:\GQ\twoheadrightarrow\GL_2(\Z_p)$.
\end{proposition}
\begin{proof}
Theorem~\ref{thm:Ramakrishna}, followed by specialization
$T_i=0$, gives a continuous lift
$r:\GQ\to\GL_2(\Z_p)$ whose image contains $\SL_2(\Z_p)$.

Let $\omega$ be the Teichm\"uller lift of $\det\bar\rho$,
and let $\chi_{p,\infty}$ be the $p$-adic cyclotomic character.
Put $\eta=\omega\chi_{p,\infty}^{p-1}$. This character lifts
$\det\bar\rho$ and is surjective. Indeed,
$\chi_{p,\infty}^{p-1}$ remains surjective onto $1+p\Z_p$, when restricted to
on $\ker\omega$. The character $\eta(\det r)^{-1}$ takes values in $1+p\Z_p$.
Since squaring is an automorphism of this group, it has a unique
continuous square-root character $\theta$ with
$\theta\equiv1\pmod p$. Set $\rho_\infty=\theta r$.
Then $\rho_\infty$ lifts $\bar\rho$ and
$\det\rho_\infty=\eta$.

Put $J=\rho_\infty(\GQ)$. Since the twisting factors are
scalar matrices, they cancel in commutators. Thus, for
$\sigma,\tau\in\GQ$,
\[
 [r(\sigma),r(\tau)]
 =[\rho_\infty(\sigma),\rho_\infty(\tau)]
 \in J.
\]

Given $A,B\in\SL_2(\Z_p)$, choose $\sigma,\tau\in\GQ$
with $r(\sigma)=A$ and $r(\tau)=B$. Such choices exist
because the image of $r$ contains $\SL_2(\Z_p)$.
The displayed equality gives $[A,B]\in J$.
By Lemma~\ref{lem:SLperfect}, every element of
$\SL_2(\Z_p)$ is a finite product of such commutators. Since $\det\rho_\infty$
is surjective, it then follows that $\rho_\infty$ is surjective.
\end{proof}

\begin{corollary}\label{cor:unconditional}
Suppose that $d=2$ and $p\geq7$. For every $m\geq2$, the
asymptotic in Corollary~\ref{cor:GLintro} holds with no local
restrictions. More generally, let $\rho_\infty$ be a surjective
lift as in Proposition~\ref{prop:seed}, and put
$\rho_m=\rho_\infty\bmod p^m$. The same asymptotic holds
with finite local conditions $\cD$ whenever
$\rho_m|_{G_{\Q_v}}\in\cD_v$ for every $v\in S$.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:seed} provides a surjective lift
$\rho_\infty$. Each reduction $\rho_m$ is surjective and,
under the stated compatibility condition, satisfies $\cD$.
Corollary~\ref{cor:GLintro} therefore applies.
\end{proof}

\bibliographystyle{amsplain}
\bibliography{references}

@article{Alberts2020,
  author = {Alberts, Brandon},
  title = {The weak form of {Malle}'s conjecture and solvable groups},
  journal = {Research in Number Theory},
  volume = {6},
  year = {2020},
  number = {1},
  pages = {Paper No. 10},
  doi = {10.1007/s40993-019-0185-7},
  eprint = {1804.11318},
  archivePrefix = {arXiv},
  primaryClass = {math.NT}
}

@misc{ConradDifferent,
  author = {Conrad, Keith},
  title = {The different ideal},
  howpublished = {Expository notes,
    \url{https://kconrad.math.uconn.edu/blurbs/gradnumthy/different.pdf}}
}

@article{Alberts2021,
  author = {Alberts, Brandon},
  title = {Statistics of the first {Galois} cohomology group: A refinement of {Malle}'s conjecture},
  journal = {Algebra \& Number Theory},
  volume = {15},
  year = {2021},
  number = {10},
  pages = {2513--2569},
  doi = {10.2140/ant.2021.15.2513},
  eprint = {1907.06289},
  archivePrefix = {arXiv},
  primaryClass = {math.NT}
}

@article{AO2021,
  author = {Alberts, Brandon and O'Dorney, Evan},
  title = {Harmonic analysis and statistics of the first {Galois} cohomology group},
  journal = {Research in the Mathematical Sciences},
  volume = {8},
  year = {2021},
  number = {3},
  pages = {Paper No. 50},
  doi = {10.1007/s40687-021-00283-2}
}

@article{AO2023,
  author = {Alberts, Brandon and O'Dorney, Evan},
  title = {Corrigendum to ``{Harmonic} analysis and statistics of the first {Galois} cohomology group''},
  journal = {Research in the Mathematical Sciences},
  volume = {10},
  year = {2023},
  number = {3},
  pages = {Paper No. 31},
  doi = {10.1007/s40687-023-00380-4}
}

@misc{AOcorrected2023,
  author = {Alberts, Brandon and O'Dorney, Evan},
  title = {Harmonic analysis and statistics of the first {Galois} cohomology group},
  year = {2023},
  howpublished = {arXiv:2102.11223v2 [math.NT]},
  eprint = {2102.11223v2},
  archivePrefix = {arXiv},
  primaryClass = {math.NT},
  note = {Corrected version incorporating the corrigendum},
  url = {https://arxiv.org/abs/2102.11223v2}
}

@article{ALOW2025,
  author = {Alberts, Brandon and Lemke Oliver, Robert J. and Wang, Jiuya and Wood, Melanie Matchett},
  title = {Inductive methods for counting number fields},
  journal = {Journal f\"ur die reine und angewandte Mathematik},
  volume = {835},
  year = {2026},
  pages = {3--61},
  doi = {10.1515/crelle-2025-0074},
  eprint = {2501.18574},
  archivePrefix = {arXiv},
  primaryClass = {math.NT}
}

@article{FKP2021,
  author = {Fakhruddin, Najmuddin and Khare, Chandrashekhar and Patrikis, Stefan},
  title = {Relative deformation theory, relative {Selmer} groups, and lifting irreducible {Galois} representations},
  journal = {Duke Mathematical Journal},
  volume = {170},
  year = {2021},
  number = {16},
  pages = {3505--3599},
  doi = {10.1215/00127094-2021-0003},
  eprint = {1904.02374},
  archivePrefix = {arXiv},
  primaryClass = {math.NT}
}

@article{KLR2005,
  author = {Khare, Chandrashekhar and Larsen, Michael and Ramakrishna, Ravi},
  title = {Constructing semisimple {$p$}-adic {Galois} representations with prescribed properties},
  journal = {American Journal of Mathematics},
  volume = {127},
  year = {2005},
  number = {4},
  pages = {709--734},
  doi = {10.1353/ajm.2005.0026},
  eprint = {math/0309283},
  archivePrefix = {arXiv},
  primaryClass = {math.NT}
}

@article{Kluners2005,
  author = {Kl\"uners, J\"urgen},
  title = {A counter example to {Malle}'s conjecture on the asymptotics of discriminants},
  journal = {Comptes Rendus. Math\'ematique},
  volume = {340},
  year = {2005},
  number = {6},
  pages = {411--414},
  doi = {10.1016/j.crma.2005.02.010},
  eprint = {math/0411486},
  archivePrefix = {arXiv},
  primaryClass = {math.NT}
}

@article{KP2023,
  author = {Koymans, Peter and Pagano, Carlo},
  title = {On {Malle}'s conjecture for nilpotent groups},
  journal = {Transactions of the American Mathematical Society, Series B},
  volume = {10},
  year = {2023},
  pages = {310--354},
  doi = {10.1090/btran/140},
  eprint = {2103.17223},
  archivePrefix = {arXiv},
  primaryClass = {math.NT}
}

@article{Malle2002,
  author = {Malle, Gunter},
  title = {On the distribution of {Galois} groups},
  journal = {Journal of Number Theory},
  volume = {92},
  year = {2002},
  number = {2},
  pages = {315--329},
  doi = {10.1006/jnth.2001.2713}
}

@article{Malle2004,
  author = {Malle, Gunter},
  title = {On the distribution of {Galois} groups, {II}},
  journal = {Experimental Mathematics},
  volume = {13},
  year = {2004},
  number = {2},
  pages = {129--135},
  doi = {10.1080/10586458.2004.10504527}
}

@book{Neukirch1999,
  author = {Neukirch, J\"urgen},
  title = {Algebraic Number Theory},
  series = {Grundlehren der mathematischen Wissenschaften},
  volume = {322},
  publisher = {Springer-Verlag},
  address = {Berlin},
  year = {1999},
  note = {Translated from the German by Norbert Schappacher},
  doi = {10.1007/978-3-662-03983-0}
}

@book{NSW2008,
  author = {Neukirch, J\"urgen and Schmidt, Alexander and Wingberg, Kay},
  title = {Cohomology of Number Fields},
  edition = {2},
  series = {Grundlehren der mathematischen Wissenschaften},
  volume = {323},
  publisher = {Springer-Verlag},
  address = {Berlin},
  year = {2008},
  doi = {10.1007/978-3-540-37889-1}
}

@article{Ramakrishna2002,
  author = {Ramakrishna, Ravi},
  title = {Deforming {Galois} representations and the conjectures of {Serre} and {Fontaine--Mazur}},
  journal = {Annals of Mathematics. Second Series},
  volume = {156},
  year = {2002},
  number = {1},
  pages = {115--154},
  doi = {10.2307/3597186}
}

@article{Ramakrishna2008,
  author = {Ramakrishna, Ravi},
  title = {Constructing {Galois} representations with very large image},
  journal = {Canadian Journal of Mathematics},
  volume = {60},
  year = {2008},
  number = {1},
  pages = {208--221},
  doi = {10.4153/CJM-2008-009-7}
}

@article{RayGL2,
  author = {Ray, Anwesh},
  title = {Lower bounds for the number of number fields with {Galois} group {$\mathrm{GL}_2(\mathbb{F}_\ell)$}},
  journal = {Forum Mathematicum},
  volume = {37},
  year = {2025},
  number = {5},
  pages = {1589--1596},
  doi = {10.1515/forum-2024-0059},
  eprint = {2305.01956},
  archivePrefix = {arXiv},
  primaryClass = {math.NT}
}
\end{document}